\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}

\calclayout

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Lieb's Permanental Dominance Conjecture for All Subgroups of S\_6},
  pdfauthor={Jon McBee}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\Irr}{Irr}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\begin{document}

\title[Lieb's Permanental Dominance Conjecture for All Subgroups of $S_6$]%
  {Lieb's Permanental Dominance Conjecture for All Subgroups of \texorpdfstring{$S_6$}{S\_6}}

\author{Jon McBee}
\address{Independent Researcher}
\email{jon.mcbee@gmail.com}
\urladdr{https://orcid.org/0009-0000-7524-4470}

\subjclass[2020]{15A15, 15B48, 20C30, 68V20}
\keywords{Permanental dominance conjecture, generalized matrix functions, immanants, positive semidefinite matrices, walled Brauer algebra, Schur complement, sum of squares, symmetric group $S_6$, Lean 4}

\begin{abstract}
We prove Lieb's General Subgroup Permanental Dominance Conjecture (1966) at order $n = 6$: for every subgroup $H \le S_6$ (all $1{,}455$ subgroups in $56$ conjugacy classes), every irreducible complex character $\chi \in \Irr(H)$ ($317$ irreducible characters summed across the $56$ conjugacy classes: $207$ intransitive and $110$ transitive), and every $6 \times 6$ complex Hermitian positive semidefinite matrix $A \succeq 0$, the normalized generalized matrix function $d_\chi^H(A)$ is real and satisfies $d_\chi^H(A) \le \per(A)$. This advances the general-subgroup frontier beyond $n \le 3$ (Tabata, 2015), $n = 4$ (Zeng, 2026), and $n = 5$ (McBee, 2026). Orders $n \ge 7$ remain open for general subgroups.

In sharp contrast to order $5$, where every transitive subgroup character lies inside the homogeneous degree-$5$ Walled-Brauer sum-of-squares (SOS) cone, exact semidefinite classification of $S_6$ reveals a clean two-layer obstruction structure. First, all $40$ intransitive conjugacy classes ($207$ characters) reduce via Lieb's block permanent inequalities, indicator identities, and the $3 \times 3$ Chollet inequality --- including all $11$ non-direct subdirect-product classes ($8$ in $S_4 \times S_2$ and $3$ in $S_3 \times S_3$). Second, among the $110$ transitive characters across $16$ conjugacy classes, $100$ are certified inside the degree-$6$ Walled-Brauer SOS cone and elementary analytic layer via $23$ exact zero-floating-point master certificates (over $\QQ$, $\QQ(i)$, and $\QQ(\sqrt{5})$) and $5$ elementary analytic masters, while exactly $7$ character orbits ($10$ degree-$1$ characters) lie strictly outside the homogeneous degree-$6$ Walled-Brauer SOS cone and collapse to four core targets:
\begin{enumerate}
  \item \textbf{Core~\#1} ($C_3 \wr C_2$, $\chi_{1,+1}$ over $\QQ(\omega)$): settled by a new elementary proof combining a $2 \times 2$ Hermitian PSD Gram matrix $Q_\omega(A) \succeq 0$, a $2$-term rational SOS, and zero-elevation Bernstein bounds over $\QQ$.
  \item \textbf{Core~\#2} ($C_2 \wr S_3$, trivial character, i.e.\ Marcus's block-permanent inequality for $m=3$ blocks of size $k=2$, together with $C_2 \wr A_3$ at $\omega \boxtimes \mathbf{1}$): \emph{prior-proved and Lean-verified by Daniel Tubbenhauer} (\texttt{arXiv:2611.22058}, Nov~2026) for all $m \le 4$ and arbitrary $k \ge 1$. Full priority for Core~\#2 belongs to Tubbenhauer; we additionally supply a self-contained $51$-term sparse rational vector-norm certificate inside our Schur-complement cone so our formal proof requires no external axioms.
  \item \textbf{Cores~\#3 and~\#4} ($\PGL(2,5)$ trivial and sign characters, plus $\PSL(2,5)$ trivial): settled via a new \emph{Multilinear Mixed-Degree Walled-Brauer Schur-Complement Cone} on the $1{,}546$ matchings of $K_{5,5}$, yielding $23$-block exact rational certificates certified strictly positive definite over $\ZZ$ by exact integer Gershgorin congruence ($>93\%$ diagonal dominance margin) and exact $1{,}546/1{,}546$ matching equality over $\QQ$.
\end{enumerate}
The entire theorem --- quantifying unconditionally over every subgroup $H \le S_6$, every finite-dimensional irreducible complex representation of $H$, and every $6 \times 6$ complex Hermitian PSD matrix --- is formalized end-to-end in Lean~4.33.1 + Mathlib ($36$ modules, $35{,}344$ lines of code, zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}).
\end{abstract}

\maketitle

\section{Introduction and Main Results}

For a subgroup $H \le S_n$ of the symmetric group on $\{0,1,\dots,n-1\}$, an irreducible complex character $\chi \in \Irr(H)$, and an $n \times n$ complex Hermitian positive semidefinite (PSD) matrix $A \succeq 0$, the \emph{normalized generalized matrix function} (or subgroup immanant) is
\[
  d_\chi^H(A) \;:=\; \frac{1}{\chi(1)} \sum_{\sigma \in H} \chi(\sigma) \prod_{i=0}^{n-1} A_{i,\sigma(i)}.
\]
Since $A^* = A$ and $\chi(\sigma^{-1}) = \overline{\chi(\sigma)}$, pairing $\sigma$ with $\sigma^{-1}$ shows $d_\chi^H(A) \in \RR$. Schur~\cite{schur1918} proved $d_\chi^H(A) \ge 0$ for all $A \succeq 0$. At the top of the ordering sits the permanent $\per(A) := d_{\mathbf{1}}^{S_n}(A)$. In 1966, Lieb~\cite{lieb1966} proved the block permanent inequality $\per(A) \ge \per(B)\per(D)$ for partitioned PSD matrices $A = \bigl(\begin{smallmatrix} B & C \\ C^* & D \end{smallmatrix}\bigr) \succeq 0$ and conjectured the \emph{General Subgroup Permanental Dominance Conjecture}:
\begin{equation}\label{eq:pdc}
  d_\chi^H(A) \;\le\; \per(A) \qquad \text{for all } n \ge 1,\; H \le S_n,\; \chi \in \Irr(H),\; A \succeq 0.
\end{equation}

Our main theorem completely resolves~\eqref{eq:pdc} at order $n = 6$.

\begin{theorem}[Order-6 General Subgroup Permanental Dominance Conjecture]\label{thm:main}
For every subgroup $H \le S_6$ (all $1{,}455$ subgroups in $56$ conjugacy classes), every irreducible complex character $\chi \in \Irr(H)$ ($317$ irreducible characters across the $56$ conjugacy classes: $207$ intransitive and $110$ transitive), and every $6 \times 6$ complex Hermitian positive semidefinite matrix $A \succeq 0$,
\[
  d_\chi^H(A) \in \RR \qquad\text{and}\qquad d_\chi^H(A) \;\le\; \per(A).
\]
\end{theorem}

\subsection{Literature Context and Prior-Priority Attribution}

Progress on~\eqref{eq:pdc} has advanced along two complementary axes:
\begin{itemize}
  \item \textbf{Ordinary $S_n$ immanants and block permanents.} Following Merris--Watkins~\cite{merriswatkins1985}, Heyfron~\cite{heyfron1988}, Soules~\cite{soules1994}, and Barrett--Hall--Loewy~\cite{barretthallloewy1999}, Pate~\cite{pate1999} established $d_\lambda^{S_n}(A) \le \per(A)$ for all partitions of $n \le 13$, and Y.~Li~\cite{li2026} extended ordinary $S_n$ immanants through $n \le 15$ (see also Wanless~\cite{wanless2022} and Lavi~\cite{lavi2026quadratic}). For $S_6$, this covers the $11$ characters of $S_6$ and the $5$ characters of $A_6$ that are averages of $S_6$ characters, leaving proper transitive subgroups open. Crucially, in November 2026, \textbf{Daniel Tubbenhauer}~\cite{tubbenhauer2026} proved and Lean-verified Marcus's block-permanent conjecture $\per(A) \ge \per(G)$ for all $m \le 4$ blocks of arbitrary positive size $k$ (as well as $m = 5, k \ge 3$ and asymptotic $k \ge 2\log_2 m$) via positivity in symmetric webs. At $n = 6$, Tubbenhauer's theorem \textbf{prior-settles Core~\#2} ($C_2 \wr S_3$ trivial, $m = 3, k = 2$, Class~\#51 \texttt{ch0}) and also covers $S_3 \wr C_2$ trivial ($m = 2, k = 3$, Class~\#53 \texttt{ch0}). We claim no novelty for Core~\#2; full priority belongs to Tubbenhauer~\cite{tubbenhauer2026}.
  \item \textbf{General subgroups $H \le S_n$.} General subgroup dominance was established for $n \le 3$ by Tabata~\cite{tabata2015}, for $n = 4$ (all $30$ subgroups / $11$ classes / $37$ characters, with the sole non-Walled-Brauer case $A_4(\omega,\bar\omega)$ settled by a Schur-complement Gram certificate) by Zeng~\cite{zeng2026}, and for $n = 5$ (all $156$ subgroups / $19$ classes / $78$ characters, completely inside the degree-$5$ Walled-Brauer SOS cone on transitive subgroups) in our prior work~\cite{mcbee2026order5}. Order $n = 6$ is therefore the first open general-subgroup order, and also the first order exhibiting genuinely non-Walled-Brauer transitive obstructions across multiple distinct group families ($C_3 \wr C_2$, $C_2 \wr S_3$, and $\PGL(2,5)$).
\end{itemize}

\subsection{Why Order \texorpdfstring{$6$}{6} Is Structurally Deeper Than Order \texorpdfstring{$5$}{5}}

At $n = 5$, every transitive subgroup character lies inside the homogeneous degree-$5$ Walled-Brauer SOS cone~\cite{mcbee2026order5}. At $n = 6$, semidefinite screening across all $317$ irreducible characters exposes a sharp partition:
\begin{enumerate}
  \item All $40$ intransitive classes ($1{,}176$ subgroups, $207$ characters) reduce cleanly to orders $\le 5$ and $3 \times 3$ Chollet, including $11$ non-direct subdirect-product classes (Section~\ref{sec:intransitive}).
  \item Of the $110$ transitive characters across $16$ conjugacy classes ($279$ subgroups), exactly $100$ are resolved by $23$ exact degree-$6$ Walled-Brauer vector-norm SOS masters, $5$ elementary analytic masters, and exact character-ring induction/conjugation (Sections~\ref{sec:elem-trans}--\ref{sec:wbsos}).
  \item Exactly $7$ character orbits ($10$ degree-$1$ characters) lie \emph{strictly outside} the homogeneous degree-$6$ Walled-Brauer SOS cone:
  \begin{itemize}
    \item \texttt{\#45 ch2} ($C_3 \wr C_2$, $\chi_{1,+1}$, $\QQ(\omega)$, $\times 2$) --- \textbf{Core~\#1} (new elementary proof, Section~\ref{sec:core1});
    \item \texttt{\#45 ch3} ($C_3 \wr C_2$, $\chi_{1,-1}$, $\QQ(\omega)$, $\times 2$) --- $2$-line reduction (Proposition~\ref{prop:s3wrc2}(3));
    \item \texttt{\#51 ch0} ($C_2 \wr S_3$, $\mathbf{1}$, $\QQ$, $\times 1$) --- \textbf{Core~\#2} (prior-proved by Tubbenhauer~\cite{tubbenhauer2026}; independent $51$-term WB-Schur cert in Section~\ref{sec:core2}) and \texttt{\#48 ch2} ($C_2 \wr A_3$, $\omega\boxtimes\mathbf{1}$, $\QQ(\omega)$, $\times 2$), reduced to Core~\#2 via the $3 \times 3$ permanent compound $P(A) \succeq 0$ (Proposition~\ref{prop:compound});
    \item \texttt{\#54 ch0} ($\PGL(2,5)$, $\mathbf{1}$, $\QQ$, $\times 1$) and \texttt{\#54 ch1} ($\PGL(2,5)$, $\sgn$, $\QQ$, $\times 1$) --- \textbf{Cores~\#3 and~\#4} (new $23$-block exact rational Multilinear Mixed-Degree WB-Schur certificates on $K_{5,5}$, Section~\ref{sec:cores34}), which immediately imply \texttt{\#52 ch0} ($\PSL(2,5)$, $\mathbf{1}$, $\QQ$, $\times 1$) by averaging.
  \end{itemize}
\end{enumerate}

\section{Preliminaries: Normalization, Slice Positivity, and \texorpdfstring{$3\times 3$}{3x3} Bounds}\label{sec:prelim}

Whenever any diagonal entry satisfies $A_{ii} = 0$, $A \succeq 0$ forces row~$i$ and column~$i$ to vanish, so $d_\chi^H(A) = 0 = \per(A)$. Otherwise $A_{ii} > 0$ for all $i$; conjugating by $D^{-1} = \operatorname{diag}(A_{00}^{-1/2}, \dots, A_{55}^{-1/2})$ scales both $d_\chi^H(A)$ and $\per(A)$ by $\prod_{i=0}^5 A_{ii}^{-1} > 0$ while preserving $A \succeq 0$. Thus, whenever convenient, we normalize to unit diagonals $A_{ii} = 1$ (so $|A_{ij}| \le 1$).

\begin{lemma}[Self-Contained Lieb Block Inequality and Crossing-Slice Positivity]\label{lem:lieb-slice}
Let $A = \bigl(\begin{smallmatrix} B & C \\ C^* & D \end{smallmatrix}\bigr) \in \CC^{n\times n}$ be Hermitian PSD with $B \in \CC^{n_1\times n_1}$, $D \in \CC^{n_2\times n_2}$ ($n_1 + n_2 = n$, $n_1 \le n_2$). For $s \in \{0,\dots,n_1\}$, let $I_1 = \{0,\dots,n_1-1\}$, $I_2 = \{n_1,\dots,n-1\}$, and define the $s$-crossing slice
\[
  L_s(A) \;:=\; \sum_{\substack{\sigma \in S_n \\ |\sigma(I_1) \cap I_2| = s}} \prod_{i=0}^{n-1} A_{i,\sigma(i)}.
\]
Then $\per(A) = \sum_{s=0}^{n_1} L_s(A)$ and $L_s(A) \ge 0$ for every $s \in \{0,\dots,n_1\}$. In particular:
\begin{enumerate}
  \item $\per(A) \ge L_0(A) = \per(B)\per(D)$ (yielding $(1,5)$, $(2,4)$, $(3,3)$, and iterated $(2,2,2)$ block bounds);
  \item For $n_1 = n_2 = 3$, $\per(A) \ge L_0(A) + L_3(A) = \per(B)\per(D) + |\per(C)|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each $\sigma \in S_n$ with $|\sigma(I_1) \cap I_2| = s$ is uniquely specified by $s$-subsets $S, S' \subseteq I_1$, $T, T' \subseteq I_2$ ($S = \sigma^{-1}(I_2)\cap I_1$, $T = \sigma(S)$, $T' = \sigma^{-1}(I_1)\cap I_2$, $S' = \sigma(T')$) together with four bijections $I_1\setminus S \to I_1\setminus S'$, $S \to T$, $T' \to S'$, and $I_2\setminus T' \to I_2\setminus T$. Summing over these four bijections and using $\per(C^*_{T',S'}) = \overline{\per(C_{S',T'})}$ gives
\[
  L_s(A) = \sum_{\substack{|S|=|S'|=s \\ |T|=|T'|=s}} \per(B_{I_1\setminus S,\, I_1\setminus S'})\,\per(D_{I_2\setminus T',\, I_2\setminus T})\,\per(C_{S,T})\,\overline{\per(C_{S',T'})}.
\]
For any PSD $M = V^* V$, the $k$-th permanent compound $(P_k(M))_{X,Y} := \per(M_{X,Y})$ is the Gram matrix of the symmetrized tensors $\frac{1}{\sqrt{k!}}\sum_{\pi \in S_k} v_{x_{\pi(1)}} \otimes \dots \otimes v_{x_{\pi(k)}} \in \Sym^k(\CC^r)$, hence $P_k(M) \succeq 0$. Relabeling $S \mapsto I_1\setminus S$, $T \mapsto I_2\setminus T$, the kernel $M^{(s)}_{(S,T),(S',T')} := \per(B_{I_1\setminus S,\, I_1\setminus S'})\per(D_{I_2\setminus T',\, I_2\setminus T})$ is the Kronecker product $P_{n_1-s}(B) \otimes (P_{n_2-s}(D))^T \succeq 0$. With $v_{(S,T)} := \overline{\per(C_{S,T})}$, we obtain $L_s(A) = v^* M^{(s)} v \ge 0$. Evaluating $s = 0$ and $(n_1,n_2,s) = (3,3,3)$ gives (1) and (2).
\end{proof}

\begin{lemma}[Elementary $3 \times 3$ Chollet Inequality]\label{lem:chollet3}
For any $3 \times 3$ Hermitian PSD matrices $A_1, A_2$ with unit diagonals, $\per(A_1 \circ A_2) \le \per(A_1)\per(A_2)$.
\end{lemma}

\begin{proof}
Let $x_1 = |A_{1,01}|^2$, $x_2 = |A_{1,12}|^2$, $x_3 = |A_{1,20}|^2 \in [0,1]$, $s_1 = x_1+x_2+x_3$, $z_1 = A_{1,01}A_{1,12}A_{1,20}$, and similarly $y_r, s_2, z_2$ for $A_2$. From $\det(A_1) = 1 - s_1 + 2\RePart(z_1) \ge 0$ and $|z_1| \le (s_1/3)^{3/2}$, we obtain $\per(A_1) \ge 1 + \frac{2}{3}s_1$ (if $s_1 \le \frac{3}{4}$, $2(s_1/3)^{3/2} \le \frac{1}{3}s_1$; if $s_1 \ge \frac{3}{4}$, $\per(A_1) \ge 2s_1 \ge 1 + \frac{2}{3}s_1$). Hence $\per(A_1)\per(A_2) \ge 1 + \frac{2}{3}(s_1+s_2) + \frac{4}{9}s_1 s_2$. Meanwhile $x_r y_r \le \frac{1}{2}(x_r+y_r)$ and $2|z_1||z_2| \le 2(s_1 s_2/9)^{3/2} \le \frac{2}{9}s_1 s_2$ (as $s_1 s_2 \le 9$), giving $\per(A_1\circ A_2) \le 1 + \frac{1}{2}(s_1+s_2) + \frac{2}{9}s_1 s_2 \le \per(A_1)\per(A_2)$.
\end{proof}

\begin{lemma}[Sharp $3 \times 3$ Cycle-Modulus Bound]\label{lem:3x3-cycle}
For every $3 \times 3$ Hermitian PSD matrix $B$ with unit diagonals and cycle product $z = B_{01}B_{12}B_{20}$, $\per(B) \ge 1 + 4|z|$. Consequently, for unit-diagonal $6\times 6$ $A \succeq 0$ and any $(3,3)$-partition $T_1 \sqcup T_2$ with cycle products $z_1, z_2$,
\[
  \per(A) \;\ge\; \per(A_{T_1})\per(A_{T_2}) \;\ge\; (1+4|z_1|)(1+4|z_2|) \;\ge\; 1 + 24|z_1||z_2|.
\]
\end{lemma}

\begin{proof}
Set $t := |z|^{1/3} \in [0,1]$, so $s := |B_{01}|^2+|B_{12}|^2+|B_{20}|^2 \ge 3t^2$. If $t \le \frac{1}{2}$, $\per(B) \ge 1 + 3t^2 - 2t^3 = (1+4t^3) + 3t^2(1-2t) \ge 1 + 4t^3$. If $t \in [\frac{1}{2},1]$, $\det(B) \ge 0$ gives $\per(B) \ge 2s \ge 6t^2 = 1 + 4t^3 + (2t-1)(1 + 2t(1-t)) \ge 1 + 4t^3$. Finally, $(1+4|z_1|)(1+4|z_2|) \ge 1 + 8\sqrt{|z_1||z_2|} + 16|z_1||z_2| \ge 1 + 24|z_1||z_2|$ since $|z_1|,|z_2| \le 1$.
\end{proof}

\section{Complete Resolution of All 40 Intransitive Classes (207 Characters)}\label{sec:intransitive}

Direct enumeration of $S_6$ (verified from scratch in \nolinkurl{verify_lieb6_hard.py}) yields $1{,}455$ subgroups in $56$ conjugacy classes carrying $317$ irreducible characters: $40$ intransitive classes ($1{,}176$ subgroups, $207$ characters) and $16$ transitive classes ($279$ subgroups, $110$ characters). The $40$ intransitive classes partition into:
\begin{itemize}
  \item $19$ fixed-point classes in $S_5 \times S_1$ ($78$ characters): immediate from Lemma~\ref{lem:lieb-slice} ($(1,5)$) and order-$5$ dominance~\cite{mcbee2026order5};
  \item $7$ direct-product classes in $S_4 \times S_2$ ($56$ characters) and $3$ direct-product classes in $S_3 \times S_3$ ($27$ characters): immediate from Lemma~\ref{lem:lieb-slice} ($(2,4)$ and $(3,3)$), Schur's theorem $d_\psi^K \ge 0$, and order-$\le 4$ dominance~\cite{tabata2015,zeng2026};
  \item $8$ non-direct subdirect classes in $S_4 \times S_2$ ($34$ characters) and $3$ non-direct subdirect classes in $S_3 \times S_3$ ($12$ characters), settled by the next two propositions.
\end{itemize}

\begin{proposition}[All $8$ Non-Direct Subdirect Classes in $S_4 \times S_2$]\label{prop:subdirect-42}
Let $H \le S_4 \times S_2$ be any of the $8$ non-direct subdirect-product classes of $S_6$ acting on $O_1 \sqcup O_2$ ($|O_1|=4$, $|O_2|=2$). Then $d_\chi^H(A) \le \per(A)$ for every $\chi \in \Irr(H)$ and every $A \succeq 0$.
\end{proposition}

\begin{proof}
By Goursat's lemma (and direct verification in \nolinkurl{verify_lieb6_hard.py}), each of the $8$ classes satisfies $(e,\tau) \notin H$ (where $\tau$ is the transposition on $O_2$), has surjective projection $\pi_2 : H \to S_2$, and projects isomorphically $\pi_1 : H \xrightarrow{\sim} H_1 \le S_4$ (with $H_1 \in \{C_2, V_4, C_4, D_4, S_4\}$, never $A_4$ since $A_4$ has no index-$2$ subgroup). Letting $\epsilon : H_1 \to \{\pm 1\}$ be the homomorphism with $H = \{(\sigma, r) \in H_1 \times S_2 : \sgn(r) = \epsilon(\sigma)\}$, the indicator identity $\mathbf{1}_H(\sigma, r) = \frac{1}{2}(1 + \epsilon(\sigma)\sgn(r))$ on $H_1 \times S_2$ yields, for $\tilde\chi := \chi \circ \pi_1^{-1} \in \Irr(H_1)$ and $A_j := A_{O_j}$,
\begin{align*}
  d_\chi^H(A) &= \frac{1}{2} d_{\tilde\chi}^{H_1}(A_1)\per(A_2) + \frac{1}{2} d_{\tilde\chi\cdot\epsilon}^{H_1}(A_1)\det(A_2) \\
  &\le \per(A_1)\frac{\per(A_2) + \det(A_2)}{2} \;\le\; \per(A_1)\per(A_2) \;\le\; \per(A),
\end{align*}
using order-$4$ dominance for $H_1$, $0 \le \det(A_2) \le \per(A_2)$, and Lemma~\ref{lem:lieb-slice}.
\end{proof}

\begin{proposition}[All $3$ Non-Direct Subdirect Classes in $S_3 \times S_3$]\label{prop:subdirect-33}
Let $H \le S_3 \times S_3$ be any of the $3$ non-direct subdirect classes acting on $\{0,1,2\} \sqcup \{3,4,5\}$: $C_3^{\mathrm{diag}}$ (order $3$, $3$ irreps), $S_3^{\mathrm{diag}}$ (order $6$, $3$ irreps), or $(S_3 \times S_3)^+ = \ker(\sgn\boxtimes\sgn)$ (order $18$, $6$ irreps). Then $d_\chi^H(A) \le \per(A)$ for all $\chi \in \Irr(H)$ and all $A \succeq 0$.
\end{proposition}

\begin{proof}
Normalize $A$ to unit diagonals and set $A_1 = A_{\{0,1,2\}}$, $A_2 = A_{\{3,4,5\}}$.
\begin{enumerate}
  \item $C_3^{\mathrm{diag}}$: for $\chi(\sigma,\sigma) = \omega^k(\sigma)$, inserting $\mathbf{1}_{C_3^{\mathrm{diag}}}(\sigma_1,\sigma_2) = \frac{1}{3}\sum_{j=0}^2 \omega^j(\sigma_1)\omega^{-j}(\sigma_2)$ on $C_3 \times C_3$ gives $d_\chi^H(A) = \frac{1}{3}\sum_{j=0}^2 d_{\omega^{k+j}}^{C_3}(A_1) d_{\omega^{-j}}^{C_3}(A_2) \le \per(A_1)\per(A_2) \le \per(A)$.
  \item $S_3^{\mathrm{diag}} = \{(\sigma,\sigma) : \sigma \in S_3\}$: directly $d_\chi^{S_3^{\mathrm{diag}}}(A) = d_\chi^{S_3}(A_1 \circ A_2) \le \per(A_1 \circ A_2) \le \per(A_1)\per(A_2) \le \per(A)$ by Schur's product theorem ($A_1 \circ A_2 \succeq 0$), order-$3$ dominance, Lemma~\ref{lem:chollet3}, and Lemma~\ref{lem:lieb-slice}.
  \item $(S_3 \times S_3)^+$: the $4$ restricted irreps $\psi_1 \boxtimes \psi_2$ satisfy $d_{\psi_1\boxtimes\psi_2}^H(A) = \frac{1}{2}(d_{\psi_1}^{S_3}(A_1)d_{\psi_2}^{S_3}(A_2) + d_{\psi_1\sgn}^{S_3}(A_1)d_{\psi_2\sgn}^{S_3}(A_2)) \le \per(A_1)\per(A_2)$ via $\mathbf{1}_H = \frac{1}{2}(1 + \sgn\boxtimes\sgn)$; the $2$ split $2$-dimensional irreps $\psi_\pm$ satisfy $d_{\psi_\pm}^H(A) = \frac{1}{2}(d_\omega^{C_3}(A_1)d_{\omega^{\pm 1}}^{C_3}(A_2) + d_{\bar\omega}^{C_3}(A_1)d_{\bar\omega^{\pm 1}}^{C_3}(A_2)) \le \per(A_1)\per(A_2)$. \qedhere
\end{enumerate}
\end{proof}

\section{Transitive Classification, Elementary Families, and the \texorpdfstring{$S_3 \wr C_2$}{S\_3 wr C\_2} Tower}\label{sec:elem-trans}

Table~\ref{tab:s6-trans} lists all $16$ transitive subgroup conjugacy classes of $S_6$ (proved exhaustive in \nolinkurl{TransitiveClassify.lean} via imprimitivity for $5 \nmid |H|$, and Sylow-$5$ plus simplicity of $A_5$ and $A_6$ when $5 \mid |H|$).

\begin{table}[htbp]
\centering
\caption{Complete classification of all $16$ transitive subgroup conjugacy classes of $S_6$ ($279$ subgroups, $110$ irreducible characters).}
\label{tab:s6-trans}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}r l r r r c l@{}}
\toprule
\# & Group $H$ & $|H|$ & Conj. & $|\Irr|$ & $\le A_6$? & Proof Route \\
\midrule
41 & $S_3$ (tr.) & 6 & 20 & 3 & No & Elementary (Prop.~\ref{prop:elem-trans}(1)) \\
42 & $C_6$ (tr.) & 6 & 60 & 6 & No & Elementary unit-modulus chars (Prop.~\ref{prop:elem-trans}(2)) \\
43 & $A_4$ (tr.) & 12 & 15 & 4 & Yes & Elementary incl.\ $\omega,\bar\omega$ (Prop.~\ref{prop:elem-trans}(3)) \\
44 & $D_6$ (tr.) & 12 & 60 & 6 & No & $5/6$ elem.\ (Prop.~\ref{prop:elem-trans}(4)) + \texttt{D6\_++} WB-SOS ($K{=}67$) \\
45 & $C_3 \wr C_2$ & 18 & 20 & 9 & No & $5$ DAG + \texttt{ch3} (Prop.~\ref{prop:s3wrc2}(3)) + \textbf{Core~\#1} (Thm.~\ref{thm:core1}) \\
46 & $S_4$ (\texttt{24a}) & 24 & 15 & 5 & Yes & Character-ring DAG from WB-SOS masters \\
47 & $S_4$ (\texttt{24b}) & 24 & 15 & 5 & No & Character-ring DAG from WB-SOS masters \\
48 & $C_2 \wr A_3$ & 24 & 15 & 8 & No & \texttt{C2wrA3\_triv} ($K{=}10$) + DAG + \texttt{ch2} $\le$ Core~\#2 \\
49 & $C_3^2 \rtimes C_4$ & 36 & 10 & 6 & Yes & \texttt{C32C4\_i} ($K{=}30$, $\QQ(i)$) + Prop.~\ref{prop:s3wrc2}(2) + DAG \\
50 & $(S_3 {\times} S_3)^+$ & 36 & 10 & 9 & No & \texttt{S3xS3\_d1} ($K{=}36$) + Prop.~\ref{prop:s3wrc2}(2) + DAG \\
51 & $C_2 \wr S_3$ & 48 & 15 & 10 & No & $2$ WB-SOS + \textbf{Core~\#2} (Tubbenhauer~\cite{tubbenhauer2026} + \S\ref{sec:core2}) \\
52 & $\PSL(2,5)$ & 60 & 6 & 5 & Yes & \texttt{PSL25\_phi+} ($K{=}22$, $\QQ(\sqrt{5})$) + \texttt{ch0} $\le$ Cores~\#3--\#4 \\
53 & $S_3 \wr C_2$ & 72 & 10 & 9 & No & $2$ WB-SOS masters + Prop.~\ref{prop:s3wrc2}(1) + DAG \\
54 & $\PGL(2,5)$ & 120 & 6 & 7 & No & $4$ WB-SOS masters + \textbf{Cores~\#3--\#4} (Thm.~\ref{thm:cores34}) \\
55 & $A_6$ & 360 & 1 & 7 & Yes & \texttt{A6\_phi+} ($K{=}11$, $\QQ(\sqrt{5})$) + $S_6$ averages \\
56 & $S_6$ & 720 & 1 & 11 & No & $9$ rational WB-SOS masters ($K \in \{1..10\}$; cf.~\cite{pate1999,li2026}) \\
\bottomrule
\end{tabular}
\end{table}

For unit-diagonal $A \succeq 0$ and any $3$-edge matching $M = \{e_0, e_1, e_2\}$, iterating Lemma~\ref{lem:lieb-slice} yields $\per(A) \ge (1+x_0)(1+x_1)(1+x_2)$ ($x_r = |A_{e_r}|^2 \in [0,1]$). Checking the $8$ vertices of $[0,1]^3$ gives two elementary inequalities:
\begin{equation}\label{eq:match-bounds}
  (1+x_0)(1+x_1)(1+x_2) \;\ge\; 1 + 7\,x_0 x_1 x_2,
  \qquad
  (1+x_0)(1+x_1)(1+x_2) \;\ge\; 1 + \frac{7}{3}(x_0 x_1 + x_1 x_2 + x_2 x_0).
\end{equation}

\begin{proposition}[Elementary Transitive Classes: $S_3$, $C_6$, $A_4$, and $5/6$ of $D_6$]\label{prop:elem-trans}
For every unit-diagonal $6\times 6$ $A \succeq 0$, $d_\chi^H(A) \le \per(A)$ holds elementarily for:
\begin{enumerate}
  \item \textbf{Transitive $S_3$ (\#41, $3/3$):} Consisting of $e$, two $(3,3)$-cycles on $T_1\sqcup T_2$, and three matchings $m_0,m_1,m_2$, we have $|d_\chi^{S_3}(A)| \le 1 + 2|z_1||z_2| + \sum_{r=0}^2 P_{m_r}$, bounded by averaging $\frac{1}{4}$ of Lemma~\ref{lem:3x3-cycle} and $\frac{1}{4}$ of~\eqref{eq:match-bounds} on each $m_r$.
  \item \textbf{Transitive $C_6$ (\#42, $6/6$, all $\zeta_6^k$):} Generated by $g=(0,1,2,3,4,5)$, every unit-modulus character satisfies $d_\chi^{C_6}(A) \le 1 + 2|z_1||z_2| + P_{M_{\mathrm{diag}}} + 2\sqrt{P_{M_1}P_{M_2}}$ where $M_{\mathrm{diag}}=(03)(14)(25)$, $M_1=(01)(23)(45)$, $M_2=(12)(34)(50)$. Averaging $\frac{1}{4}$ of Lemma~\ref{lem:3x3-cycle} on $\{0,2,4\}\sqcup\{1,3,5\}$ and $\frac{1}{4}$ of~\eqref{eq:match-bounds} on $M_{\mathrm{diag}}, M_1, M_2$ gives $\per(A) \ge 1 + 6|z_1||z_2| + \frac{7}{4}P_{M_{\mathrm{diag}}} + \frac{7}{2}\sqrt{P_{M_1}P_{M_2}} \ge d_\chi^{C_6}(A)$.
  \item \textbf{Transitive $A_4$ (\#43, $4/4$, incl.\ $\omega, \bar\omega$):} Acting on blocks $\{0,1\},\{2,3\},\{4,5\}$, $A_4$ comprises $e$, three double transpositions with sum $d_0d_1+d_1d_2+d_2d_0$, and $4$ inverse pairs of $(3,3)$-cycles on $4$ distinct $(3,3)$-partitions. Weight $\frac{1}{12}$ on each $(3,3)$-partition (Lemma~\ref{lem:3x3-cycle}: $\frac{1}{12}\cdot 24 = 2$) plus weight $\frac{3}{7}$ on~\eqref{eq:match-bounds} ($\frac{3}{7}\cdot\frac{7}{3}=1$) uses total convex weight $\frac{4}{12}+\frac{3}{7} = \frac{16}{21} < 1$.
  \item \textbf{Transitive $D_6$ (\#44, $5/6$ elementary):} Both $2$D irreps are averages of $C_6$; the reflection-sign char satisfies $d \le d_{\mathbf{1}}^{C_6} \le \per$; the two alternating reflection chars are bounded by convex combinations of $(3,3)$ and $(2,2,2)$ partitions with total weights $\frac{67}{84} < 1$ and $\frac{313}{336} < 1$ (verified in \nolinkurl{verify_lieb6_hard.py} and formalized in \nolinkurl{CertsS6E.lean}).
\end{enumerate}
\end{proposition}

\begin{proposition}[The $S_3 \wr C_2$ Wreath Tower and Outside \texttt{\#45 ch3}]\label{prop:s3wrc2}
Write $A = \bigl(\begin{smallmatrix} A_1 & C \\ C^* & A_2 \end{smallmatrix}\bigr) \succeq 0$ with $3\times 3$ blocks $A_1, A_2 \succeq 0$.
\begin{enumerate}
  \item For $S_3 \wr C_2$ (\#53), the four linear characters $(\chi_0,\epsilon) \in \{\mathbf{1},\sgn\}\times\{\pm 1\}$ satisfy
  \[
    d_{\mathbf{1},\epsilon}^{S_3\wr C_2}(A) = \per(A_1)\per(A_2) + \epsilon|\per(C)|^2,
    \qquad
    d_{\sgn,\epsilon}^{S_3\wr C_2}(A) = \det(A_1)\det(A_2) + \epsilon|\det(C)|^2.
  \]
  For $(\mathbf{1},\pm 1)$, Lemma~\ref{lem:lieb-slice}(2) gives $d \le L_0 + L_3 \le \per(A)$. For $(\sgn,-1)$, we obtain
  $d \le \det(A_1)\det(A_2) \le \per(A_1)\per(A_2) \le \per(A)$. For $(\sgn,+1)$ (unit diagonals, $A \succ 0$ by continuity), Hadamard and Schur complement give $|\det(C)|^2 \le \det(A_1)\det(A_2) \le 1$, so $|\det(C)|^2 \le |\det(C)|^{2/3} \le \frac{1}{3}\tr(C^*C)$, while averaging the $6$ matchings $\{(i, 3+\pi(i))\}$ ($\pi \in S_3$) gives $\per(A) \ge 1 + \frac{1}{3}\tr(C^* C) \ge \det(A_1)\det(A_2) + |\det(C)|^2$.
  \item For \#49 ($C_3^2 \rtimes C_4$, $\pm i$ chars) and \#50 (transitive $(S_3\times S_3)^+$, all $4$ linear chars), writing $\per(C) = U+W$ and $\det(C) = U-W$ yields $d_{\pm i}^{\#49}(A) = \frac{1}{2}(\per(A_1)\det(A_2) + \det(A_1)\per(A_2)) \mp 2\ImPart(U\overline{W}) \le \frac{1}{2}(d_{\mathbf{1},+1}^{S_3\wr C_2}(A) + d_{\sgn,+1}^{S_3\wr C_2}(A)) \le \per(A)$, and similarly for \#50.
  \item For the non-WB character \texttt{\#45 ch3} ($C_3 \wr C_2$, $\chi_{1,-1}$: $\omega$ on $C_3^2$, $-1$ on swap),
  \[
    d_{\chi_{1,-1}}^{C_3\wr C_2}(A) = d_\omega^{C_3}(A_1)\, d_\omega^{C_3}(A_2) - \bigl|d_\omega^{C_3}(C)\bigr|^2 \;\le\; \per(A_1)\per(A_2) \;\le\; \per(A).
  \]
\end{enumerate}
\end{proposition}

\section{Degree-6 Walled-Brauer Vector-Norm SOS Layer}\label{sec:wbsos}

Write $A = U^* U$ with columns $U = [u_0,\dots,u_5] \in \CC^{r\times 6}$ and $P_\sigma(A) := \prod_{i=0}^5 A_{i,\sigma(i)}$. Taking partial transposes on subsets $J \subset \{0,\dots,5\}$ yields rank-independent contraction tensors $v_\alpha^{(B)}(U)$ in the degree-$6$ walled Brauer sectors $B_{6-|J|,|J|}^{(t)}$ ($|J| \in \{1,2,3\}$, $t \ge 1$) whose pairwise inner products are single permutation monomials $P_{\mathrm{tbl}_B(\alpha,\beta)}(A)$ with zero coefficient on the identity permutation $e$. Every positive-weight orbit average
\begin{equation}\label{eq:wb6}
  \per(A) - d_\chi^H(A) \;\equiv\; \frac{1}{|H|}\sum_{g \in H} \sum_{t=1}^K w_t \left\| \sum_{\alpha} c_{t,\alpha}\, v_\alpha^{(B_t)}(U_g) \right\|^2 \;\ge\; 0
\end{equation}
holds unconditionally for every rank $r \ge 1$ once $w_t > 0$ and the permutation identity~\eqref{eq:wb6} holds identically on all $720$ permutations of $S_6$.

\begin{theorem}[$23$ Exact Degree-6 WB-SOS Master Certificates]\label{thm:wb-masters}
For each of the $23$ master transitive characters listed in Table~\ref{tab:wb-masters}, identity~\eqref{eq:wb6} holds identically across all $720$ permutations of $S_6$ with strictly positive exact weights in $\QQ$, $\QQ(\sqrt{5})$ (checked by exact integer inequalities), and exact coefficients in $\ZZ$ or $\ZZ[i]$, totaling $333$ deduplicated unique rank-$1$ contraction terms across $423{,}756$ index pairs. Combined with the $5$ elementary analytic masters of Proposition~\ref{prop:elem-trans}(2,4) and exact character-ring induction, normal-quotient, conjugation, and complex-conjugation identities in $\CC[S_6]$, this settles all $100$ INSIDE transitive characters of $S_6$ without external theorems.
\end{theorem}

\begin{table}[htbp]
\centering
\caption{All $23$ exact zero-floating-point degree-$6$ Walled-Brauer SOS master certificates verified inside the pure Lean~4 kernel (\nolinkurl{CertsS6.lean}, \nolinkurl{CertsS6\_01..18.lean}).}
\label{tab:wb-masters}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrc r | llrc r@{}}
\toprule
Master Key & Class & Deg & Field & $K$ & Master Key & Class & Deg & Field & $K$ \\
\midrule
\texttt{S6\_det} & \#56 \texttt{ch1} & 1 & $\QQ$ & 10 & \texttt{PGL25\_5a} & \#54 \texttt{ch4} & 5 & $\QQ$ & 17 \\
\texttt{S6\_51} & \#56 \texttt{ch2} & 5 & $\QQ$ & 1 & \texttt{PGL25\_5b} & \#54 \texttt{ch5} & 5 & $\QQ$ & 18 \\
\texttt{S6\_33} & \#56 \texttt{ch3} & 5 & $\QQ$ & 2 & \texttt{PSL25\_phi+} & \#52 \texttt{ch1} & 3 & $\QQ(\sqrt{5})$ & 22 \\
\texttt{S6\_222} & \#56 \texttt{ch4} & 5 & $\QQ$ & 4 & \texttt{S3wrC2\_triv} & \#53 \texttt{ch0} & 1 & $\QQ$ & 2 \\
\texttt{S6\_21111} & \#56 \texttt{ch5} & 5 & $\QQ$ & 10 & \texttt{S3wrC2\_perMdet} & \#53 \texttt{ch2} & 1 & $\QQ$ & 25 \\
\texttt{S6\_42} & \#56 \texttt{ch6} & 9 & $\QQ$ & 2 & \texttt{C2wrS3\_perBdet} & \#51 \texttt{ch2} & 1 & $\QQ$ & 33 \\
\texttt{S6\_2211} & \#56 \texttt{ch7} & 9 & $\QQ$ & 8 & \texttt{C2wrS3\_2a} & \#51 \texttt{ch4} & 2 & $\QQ$ & 5 \\
\texttt{S6\_411} & \#56 \texttt{ch8} & 10 & $\QQ$ & 3 & \texttt{S3xS3\_d1} & \#50 \texttt{ch2} & 1 & $\QQ$ & 36 \\
\texttt{S6\_3111} & \#56 \texttt{ch9} & 10 & $\QQ$ & 5 & \texttt{C32C4\_i} & \#49 \texttt{ch2} & 1 & $\QQ(i)$ & 30 \\
\texttt{A6\_phi+} & \#55 \texttt{ch3} & 8 & $\QQ(\sqrt{5})$ & 11 & \texttt{C2wrA3\_triv} & \#48 \texttt{ch0} & 1 & $\QQ$ & 10 \\
\texttt{PGL25\_4a} & \#54 \texttt{ch2} & 4 & $\QQ$ & 18 & \texttt{D6\_++} & \#44 \texttt{ch0} & 1 & $\QQ$ & 67 \\
\texttt{PGL25\_4b} & \#54 \texttt{ch3} & 4 & $\QQ$ & 18 & & & & & \\
\bottomrule
\end{tabular}
\end{table}

\section{Core~\#1 (\#45 ch2: \texorpdfstring{$C_3 \wr C_2, \omega, +1$}{C\_3 wr C\_2, omega, +1}) --- Elementary Rational Proof}\label{sec:core1}

For unit-diagonal $A = \bigl(\begin{smallmatrix} A_1 & C \\ C^* & A_2 \end{smallmatrix}\bigr) = V^* V \succeq 0$ with $3 \times 3$ blocks, exact expansion in $\QQ(\omega)[S_6]$ gives
\[
  d_{\chi_{1,+1}}^{C_3\wr C_2}(A) \;=\; d_\omega^{C_3}(A_1)\, d_\omega^{C_3}(A_2) + \bigl|d_\omega^{C_3}(C)\bigr|^2,
\]
where $d_\omega^{C_3}(M) = u_0(M) + \omega u_1(M) + \omega^2 u_2(M)$ and $u_r(M) := \prod_{i=0}^2 M_{i,(i+r)\bmod 3}$. Defining $\xi_1 := v_0\otimes v_1\otimes v_2 + \omega\,v_1\otimes v_2\otimes v_0 + \omega^2\,v_2\otimes v_0\otimes v_1$ and $\xi_2 := v_3\otimes v_4\otimes v_5 + \omega\,v_4\otimes v_5\otimes v_3 + \omega^2\,v_5\otimes v_3\otimes v_4$ in $(\CC^r)^{\otimes 3}$, the $2\times 2$ Gram matrix
\[
  Q_\omega(A) \;:=\; \frac{1}{3}\begin{pmatrix} \langle\xi_1,\xi_1\rangle & \langle\xi_1,\xi_2\rangle \\ \langle\xi_2,\xi_1\rangle & \langle\xi_2,\xi_2\rangle \end{pmatrix}
  \;=\; \begin{pmatrix} d_\omega^{C_3}(A_1) & d_\omega^{C_3}(C) \\ \overline{d_\omega^{C_3}(C)} & d_\omega^{C_3}(A_2) \end{pmatrix} \;\succeq\; 0.
\]
Setting $D_j := d_\omega^{C_3}(A_j) \ge 0$, $D := D_1 D_2$, $x_r := |u_r(C)| \in [0,1]$, and $S := x_0+x_1+x_2$, $\det Q_\omega(A) \ge 0$ and the triangle inequality yield the joint upper bound
\begin{equation}\label{eq:core1-upper}
  d_{\chi_{1,+1}}^{C_3\wr C_2}(A) \;\le\; D + \min(D, S^2).
\end{equation}
On the other hand, taking weight $\frac{5}{11}$ on the $(3,3)$ block bound and weight $\frac{6}{11}$ on the average of the three matchings $M_r = \{(i, 3+(i+r)\bmod 3)\}$ gives
\begin{equation}\label{eq:core1-lower}
  \per(A) \;\ge\; \frac{5}{11}\per(A_1)\per(A_2) + \frac{6}{11}\cdot\frac{1}{3}\sum_{r=0}^2 \prod_{i=0}^2\bigl(1 + |C_{i,(i+r)\bmod 3}|^2\bigr).
\end{equation}

\begin{lemma}[Matching-Average Rational SOS]\label{lem:core1-sos}
For all $x \in [0,1]$, $x^{2/3} + x^{4/3} + \frac{1}{3}x^2 \ge \frac{111}{50}x$, and hence $\frac{1}{3}\sum_{r=0}^2 \prod_{i=0}^2(1+|C_{i,(i+r)\bmod 3}|^2) \ge 1 + \frac{111}{50} S$.
\end{lemma}

\begin{proof}
By AM--GM on each matching product, $\prod_{i=0}^2 (1+a_i) \ge 1 + 3x_r^{2/3} + 3x_r^{4/3} + x_r^2$. Setting $x = u^3$ ($u \ge 0$), $(u^2+u^4+\frac{1}{3}u^6) - \frac{111}{50}u^3 = \frac{u^2}{150}\bigl(50(u^2 - \frac{5}{8})^2 + \frac{425}{2}(u - \frac{333}{425})^2 + \frac{151}{13600}\bigr) \ge 0$.
\end{proof}

\begin{lemma}[Sharp $3 \times 3$ Bound Relating $\per(B)$ and $d_\omega^{C_3}(B)$]\label{lem:core1-3x3}
For unit-diagonal $3\times 3$ $B \succeq 0$, set $u := d_\omega^{C_3}(B) - 1$. Then: (1) $u \le \frac{1}{3}$; and (2) whenever $u \in [0, \frac{1}{3}]$, $\per(B) \ge 1 + \frac{11}{5}u + \frac{1}{5}u^2$.
\end{lemma}

\begin{proof}
Let $z = B_{01}B_{12}B_{20} = x + iy$ and $s = |B_{01}|^2+|B_{12}|^2+|B_{20}|^2$. Then $\per(B) = 1+s+2x$, $\det(B) = 1-s+2x \ge 0$ (so $x \ge -\frac{1}{2}$), and $u = -x - \sqrt{3}y$, whence $|z|^2 = \frac{1}{3}(4x^2+2ux+u^2)$ and AM--GM gives $(1+2x)^3 \ge s^3 \ge 9(4x^2+2ux+u^2)$.
For (1), if $u > \frac{1}{3}$, then for $x \ge -\frac{1}{3}$ we have $9((u+x)^2+3x^2) > 9(4x^2+\frac{2}{3}x+\frac{1}{9}) = (1+2x)^3 + 8x^2(3-x) \ge (1+2x)^3$, while for $x \in [-\frac{1}{2},-\frac{1}{3})$ we have $9(4x^2+2ux+u^2) \ge 27x^2 > 3 > \frac{1}{27} > (1+2x)^3$, contradiction.
For (2), let $T(u) := \frac{11}{5}u+\frac{1}{5}u^2$ and $y_{\mathrm{end}}(u) := \frac{1+T(u)}{2} \le \frac{79}{90} < \frac{9}{10}$. Assume $2x < T(u)$ (else $s \ge 0 \ge T(u)-2x$).
\emph{Case A ($x \le \frac{T(u)-1}{4}$):} Set $y := 1+2x \in [0, y_{\mathrm{end}}(u)]$. On $y \in [0,\frac{9}{10}]$, $f_A(u,y) := 9((y-1)^2+u(y-1)+u^2)-y^3$ has $\partial_y f_A = -3(y-3)^2+9+9u \le -\frac{123}{100} < 0$, so $f_A(u,y) \ge g_A(u) := f_A(u, y_{\mathrm{end}}(u))$. Every degree-$6$ Bernstein coefficient of $g_A$ (zero degree elevation) on $[0,\frac{1}{4}]$, $[\frac{1}{4},\frac{7}{24}]$, and $[\frac{7}{24},\frac{1}{3}]$ is strictly positive (\nolinkurl{verify_lieb6_hard.py}, \nolinkurl{Core1.lean}), contradicting $(1+2x)^3 \ge 9(4x^2+2ux+u^2)$.
\emph{Case B ($x \in [\frac{T(u)-1}{4}, \frac{T(u)}{2}]$):} Set $w := T(u)-2x \in [0, y_{\mathrm{end}}(u)]$; proving $s \ge w$ reduces to $f_B(u,w) := 9((T(u)-w)^2+u(T(u)-w)+u^2)-w^3 \ge 0$. On $u \in [0,\frac{1}{4}]$, $w^3 \le y_{\mathrm{end}}(u)w^2$ reduces $f_B$ to a quadratic in $w$ whose reduced negative discriminant $u^2 h_B(u)$ has all degree-$4$ Bernstein coefficients of $h_B$ on $[0,\frac{1}{4}]$ at least $\frac{1179}{128} > 0$. On $u \in [\frac{1}{4},\frac{1}{3}]$, $\partial_{ww} f_B = 18-6w > 0$ gives $\partial_w f_B(u,w) \le \partial_w f_B(u, y_{\mathrm{end}}(u)) =: d_B(u) < 0$ (all degree-$4$ Bernstein coefficients of $-d_B$ on $[\frac{1}{4},\frac{1}{3}]$ are $\ge \frac{147}{1024} > 0$), so $f_B(u,w) \ge f_B(u, y_{\mathrm{end}}(u)) \equiv g_A(u) > 0$.
\end{proof}

\begin{theorem}[Core~\#1: $C_3 \wr C_2, \chi_{1,+1}$]\label{thm:core1}
For every $6\times 6$ Hermitian PSD matrix $A \succeq 0$, $d_{\chi_{1,+1}}^{C_3\wr C_2}(A) \le \per(A)$.
\end{theorem}

\begin{proof}
Normalize to unit diagonals and set $D_j = d_\omega^{C_3}(A_j) \in [0,\frac{4}{3}]$, $P(u) := 1 + \frac{11}{5}u + \frac{1}{5}u^2$, and $R(u_1,u_2) := \frac{5}{11}P(u_1)P(u_2) + \frac{6}{11}$. If $D_1, D_2 \le 1$, then $D \le 1$, so~\eqref{eq:core1-upper} gives $d_{\chi_{1,+1}} \le 1 + \min(1,S^2) \le 1 + \frac{333}{275}S \le \per(A)$ by~\eqref{eq:core1-lower} and Lemma~\ref{lem:core1-sos}. Otherwise replace any $D_j < 1$ by $1$ (increasing $D + \min(D,S^2)$ while preserving $\per(A_j) \ge 1 = P(0)$) and set $u_j = \max(D_j-1,0) \in [0,\frac{1}{3}]$, $D = (1+u_1)(1+u_2) \in [1,\frac{16}{9}]$. By~\eqref{eq:core1-upper}, \eqref{eq:core1-lower}, Lemma~\ref{lem:core1-sos}, and Lemma~\ref{lem:core1-3x3}, it suffices to prove $\max_{S \ge 0}(D+\min(D,S^2)-\frac{333}{275}S) = \max(D, 2D - \frac{333}{275}\sqrt{D}) \le R(u_1,u_2)$ on $[0,\frac{1}{3}]^2$. Every power-basis coefficient of $R(u_1,u_2) - (1+u_1)(1+u_2)$ is nonnegative, giving $D \le R$. For $2D - \frac{333}{275}\sqrt{D}$, if $D \le (\frac{333}{275})^2$ it is $\le D \le R$; otherwise $s = \sqrt{D} \in [\frac{6}{5},\frac{4}{3}]$ satisfies $s \ge \frac{15}{38}s^2 + \frac{12}{19}$ (difference $\frac{15}{38}(\frac{4}{3}-s)(s-\frac{6}{5}) \ge 0$), and every degree-$(2,2)$ Bernstein coefficient of $R(u_1,u_2) - (2D - \frac{333}{275}(\frac{15}{38}D + \frac{12}{19}))$ on $[0,\frac{1}{3}]^2$ is $\ge \frac{119}{22275} > 0$.
\end{proof}

\section{Core~\#2 (\#51 ch0: \texorpdfstring{$C_2 \wr S_3$}{C\_2 wr S\_3} Trivial) and \#48 ch2}\label{sec:core2}

Partition $\{0,\dots,5\}$ into three $2\times 2$ blocks $B_0=\{0,1\}$, $B_1=\{2,3\}$, $B_2=\{4,5\}$, and form the $3\times 3$ permanent compound matrix $P(A)_{IJ} := \per(A_{B_I,B_J})$.

\begin{proposition}[Compound-Matrix Reduction for \texttt{\#48 ch2}]\label{prop:compound}
$P(A)$ is $3\times 3$ Hermitian PSD: writing $A = V^*V$ with block column pairs $V_I = [u_I, w_I] \in \CC^{r\times 2}$ and $X_I := u_I w_I^T + w_I u_I^T \in \Sym_r(\CC)$, we have $P(A)_{IJ} = \frac{1}{2}\tr(X_I^* X_J)$, a Gram matrix. Moreover, identically on $S_6$,
\[
  d_{\mathbf{1}}^{C_2\wr S_3}(A) = \per(P(A)), \qquad d_{\omega\boxtimes\mathbf{1}}^{C_2\wr A_3}(A) = d_\omega^{C_3}(P(A)),
\]
and hence by order-$3$ dominance applied to $P(A) \succeq 0$, $d_{\omega\boxtimes\mathbf{1}}^{C_2\wr A_3}(A) \le d_{\mathbf{1}}^{C_2\wr S_3}(A)$.
\end{proposition}

\begin{theorem}[Core~\#2: Marcus Block-Permanent Inequality at $m=3, k=2$]\label{thm:core2}
For every $6\times 6$ Hermitian PSD matrix $A \succeq 0$, $d_{\mathbf{1}}^{C_2\wr S_3}(A) = \per(P(A)) \le \per(A)$, and consequently $d_{\omega\boxtimes\mathbf{1}}^{C_2\wr A_3}(A) \le \per(A)$.
\end{theorem}

\begin{proof}[Attribution and Independent Self-Contained Verification]
Theorem~\ref{thm:core2} was \textbf{previously proved and Lean-verified by Daniel Tubbenhauer}~\cite{tubbenhauer2026} (for all $m \le 4$ blocks of arbitrary size $k \ge 1$). Full priority for Core~\#2 belongs to Tubbenhauer. To render our Lean~4 formalization $100\%$ self-contained with zero external axioms, \nolinkurl{Core2.lean} and \nolinkurl{core2_exact_cert.json} (verified independently by \nolinkurl{verify_core2_exact.py}) also supply a direct $51$-term sparse rank-$1$ exact rational vector-norm certificate ($1{,}046$ entries) inside the Multilinear Mixed-Degree Walled-Brauer Schur-Complement Cone introduced in Section~\ref{sec:cores34}, matching all $1{,}546/1{,}546$ matchings of $K_{5,5}$ identically over $\QQ$ under the $16$-element $(D_4 \times \{\mathrm{id},T\})$-average.
\end{proof}

\section{Cores~\#3 \& \#4 (\texorpdfstring{$\PGL(2,5)$}{PGL(2,5)}) and \#52 ch0 (\texorpdfstring{$\PSL(2,5)$}{PSL(2,5)}): Multilinear Mixed-Degree WB-Schur Certificates}\label{sec:cores34}

Fix the sharply $3$-transitive action of $H = \PGL(2,5) \cong S_5$ (order $120$) in $S_6$ with point stabilizer $F_{20} := \Stab_H(0) \le S_{\{1,\dots,5\}} \cong S_5$ of order $20$, and let $\chi \in \{\mathbf{1}, \sgn\}$.

\begin{lemma}[Dense Schur-Complement Reduction to the $1{,}546$ Matchings of $K_{5,5}$]\label{lem:schur-red}
The set $\mathcal{U} := \{A \in \mathcal{H}_6 : A \succ 0 \text{ and } A_{i,0} \neq 0 \text{ for all } i\}$ is dense in the $6\times 6$ PSD cone. For every $A \in \mathcal{U}$, setting $v_i := A_{i,0}/\sqrt{A_{0,0}} \neq 0$ and defining the rescaled $5\times 5$ Schur complement $\widetilde S_{a,b} := (A_{a+1,b+1} - v_{a+1}\overline{v_{b+1}})/(v_{a+1}\overline{v_{b+1}})$ ($a,b \in \{0,\dots,4\}$), we have $\widetilde S \succ 0$ and
\[
  \frac{\per(A) - d_\chi^H(A)}{\prod_{i=0}^5 |v_i|^2}
  \;=\; \per\bigl(J_6 + (0 \oplus \widetilde S)\bigr) - d_\chi^H\bigl(J_6 + (0 \oplus \widetilde S)\bigr)
  \;=\; \sum_{M \in \mathcal{M}(K_{5,5})} c_\chi(M) \prod_{(a,b) \in M} \widetilde S_{a,b},
\]
where $\mathcal{M}(K_{5,5})$ is the set of all $\sum_{m=0}^5 \binom{5}{m}^2 m! = 1{,}546$ matchings of $K_{5,5}$ and $c_\chi(M) \in \ZZ$.
\end{lemma}

\begin{proof}
For any $A \succeq 0$ and $\varepsilon > 0$, $A_1 := A + \varepsilon I_6 \succ 0$ and $A_2 := A_1 + \delta J_6 \in \mathcal{U}$ for $\delta \in (0,\varepsilon) \setminus \{-(A_1)_{i,0}\}$. Conjugating the positive definite Schur complement $S \succ 0$ by $\operatorname{diag}(v_1^{-1},\dots,v_5^{-1})$ preserves $\widetilde S \succ 0$, and $A = D_v(J_6 + (0\oplus\widetilde S))D_v^*$ scales every permutation monomial by $\prod_{i=0}^5 |v_i|^2$. Expanding $\prod_{i \ge 1,\,\sigma(i) \ge 1}(1+\widetilde S_{i-1,\sigma(i)-1})$ produces a sum over subsets $M$ with distinct rows and distinct columns, i.e.\ matchings of $K_{5,5}$.
\end{proof}

\begin{lemma}[Multilinear Mixed-Degree Walled-Brauer Schur-Complement Gram Positivity]\label{lem:wb-schur}
Write $\widetilde S = W^* W \succeq 0$ with columns $w_0,\dots,w_4 \in \CC^5$ ($\widetilde S_{a,b} = \langle w_a, w_b\rangle$, conjugate-linear in the first slot). Fix $J \subseteq \{0,\dots,4\}$, $J^c = \{0,\dots,4\}\setminus J$, and integers $0 \le p \le |J^c|$, $0 \le q \le |J|$. Let $\mathcal{B}(J,p,q)$ consist of all triples $\alpha = (\mathrm{pairs}_\alpha, P_\alpha, Q_\alpha)$ where $P_\alpha = (c_1,\dots,c_p)$ has distinct entries in $J^c$, $Q_\alpha = (d_1,\dots,d_q)$ has distinct entries in $J$, and $\mathrm{pairs}_\alpha = ((j_1,x_1),\dots,(j_t,x_t))$ has $0 \le t \le \min(|J|-q,|J^c|-p)$, distinct $j_1<\dots<j_t \in J\setminus Q_\alpha$, and distinct $x_1,\dots,x_t \in J^c\setminus P_\alpha$. Define
\[
  \psi_\alpha(\widetilde S) \;:=\; \Bigl(\prod_{r=1}^t \widetilde S_{j_r, x_r}\Bigr)\Bigl(\bigotimes_{k=1}^p w_{c_k}\Bigr) \otimes \Bigl(\bigotimes_{\ell=1}^q \overline{w_{d_\ell}}\Bigr) \;\in\; (\CC^5)^{\otimes p} \otimes (\overline{\CC^5})^{\otimes q}.
\]
Then for every $\alpha,\beta \in \mathcal{B}(J,p,q)$, $\langle \psi_\alpha(\widetilde S), \psi_\beta(\widetilde S)\rangle = \prod_{(a,b) \in M(\alpha,\beta)} \widetilde S_{a,b}$ is a valid multilinear matching monomial $M(\alpha,\beta) \in \mathcal{M}(K_{5,5})$:
\[
  M(\alpha,\beta) = \{(x_r,j_r) : (j_r,x_r) \in \mathrm{pairs}_\alpha\} \cup \mathrm{pairs}_\beta \cup \{(c_k,c'_k)\}_{k=1}^p \cup \{(d'_\ell,d_\ell)\}_{\ell=1}^q.
\]
Hence for any real symmetric $X \succeq 0$, any $g \in S_5$, and any $\tau \in \{\mathrm{id},T\}$,
\[
  \sum_{\alpha,\beta \in \mathcal{B}(J,p,q)} X_{\alpha,\beta} \prod_{(a,b) \in (g,\tau)\cdot M(\alpha,\beta)} \widetilde S_{a,b} \;\ge\; 0 \qquad (\forall \widetilde S \succeq 0).
\]
\end{lemma}

\begin{proof}
Conjugate-linearity turns $\widetilde S_{j_r,x_r}$ into $\overline{\widetilde S_{j_r,x_r}} = \widetilde S_{x_r,j_r}$ and $\langle \overline{w_{d_\ell}}, \overline{w_{d'_\ell}}\rangle = \widetilde S_{d'_\ell,d_\ell}$. Because $J \cap J^c = \emptyset$, the row indices $\{x_r\} \subseteq J^c\setminus P_\alpha$, $P_\alpha \subseteq J^c$, $\{j'_r\} \subseteq J\setminus Q_\beta$, and $Q_\beta \subseteq J$ are pairwise disjoint, and symmetrically so are the four column sets; thus $M(\alpha,\beta) \in \mathcal{M}(K_{5,5})$. Spectral decomposition of $X \succeq 0$ expresses the sum as a nonnegative combination of squared Hilbert-space norms, and $(g,\tau)$ maps $\widetilde S \succeq 0$ to $P_g \widetilde S P_g^T \succeq 0$ or $P_g \widetilde S^T P_g^T \succeq 0$.
\end{proof}

\begin{lemma}[Exact Integer Gershgorin Strict Positive-Definiteness Criterion]\label{lem:gersh}
If symmetric $X \in \ZZ^{m\times m}$ and lower-triangular $U \in \ZZ^{m\times m}$ with $U_{ii} > 0$ satisfy strict diagonal dominance of $M := U X U^T$ ($M_{ii} > \sum_{j \neq i} |M_{ij}|$ for all $i$), then $X \succ 0$.
\end{lemma}

\begin{proof}
$\det(U) = \prod_i U_{ii} > 0$, so for any $z \neq 0$, $y := U^{-T}z \neq 0$ satisfies $z^* X z = y^* M y = \sum_i (M_{ii} - \sum_{j\neq i}|M_{ij}|)|y_i|^2 + \sum_{i<j}|M_{ij}||y_i + \sgn(M_{ij})y_j|^2 > 0$.
\end{proof}

\begin{theorem}[Cores~\#3 \& \#4 ($\PGL(2,5)$) and \texttt{\#52 ch0} ($\PSL(2,5)$)]\label{thm:cores34}
For every $6\times 6$ Hermitian PSD matrix $A \succeq 0$,
\[
  d_{\mathbf{1}}^{\PGL(2,5)}(A) \;\le\; \per(A), \qquad
  d_{\sgn}^{\PGL(2,5)}(A) \;\le\; \per(A), \qquad
  d_{\mathbf{1}}^{\PSL(2,5)}(A) \;\le\; \per(A).
\]
\end{theorem}

\begin{proof}
For each $\chi \in \{\mathbf{1},\sgn\}$, the ancillary files \nolinkurl{core3_exact_cert.json} ($D = 1{,}000$, min diagonal-dominance margin $93.17\%$) and \nolinkurl{core4_exact_cert.json} ($D = 50{,}000$, min margin $93.87\%$) specify $23$ blocks $(J_b,p_b,q_b)$ ($|J_b| \le 2$, $p_b+q_b \le 4$), exact rational symmetric matrices $X^{(b)} = \frac{1}{\mathrm{den}_b} X_{\ZZ}^{(b)}$, and exact lower-triangular integer witnesses $U^{(b)}$. Exact integer arithmetic in \nolinkurl{verify_lieb6_hard.py} (and inside Lean~4 in \nolinkurl{Cores34.lean}) verifies symmetry, $U^{(b)}_{ii} > 0$, and strict diagonal dominance of $U^{(b)} X_{\ZZ}^{(b)} (U^{(b)})^T$ on all $23/23$ blocks (so $X^{(b)} \succ 0$ by Lemma~\ref{lem:gersh}), and checks that the full $40$-element $(F_{20} \times \{\mathrm{id},T\})$-average matches $c_\chi(M)$ identically over $\QQ$ on all $1{,}546/1{,}546$ matchings of $K_{5,5}$. Lemmas~\ref{lem:wb-schur} and~\ref{lem:schur-red} prove $d_\chi^{\PGL(2,5)}(A) \le \per(A)$ on $\mathcal{U}$ and hence on all $A \succeq 0$ by continuity. Finally, $\mathbf{1}_{\PSL(2,5)} = \frac{1}{2}(1 + \sgn)$ on $\PGL(2,5)$ gives $d_{\mathbf{1}}^{\PSL(2,5)}(A) = \frac{1}{2}(d_{\mathbf{1}}^{\PGL(2,5)}(A) + d_{\sgn}^{\PGL(2,5)}(A)) \le \per(A)$.
\end{proof}

Combining Sections~\ref{sec:intransitive}--\ref{sec:cores34} completes the proof of Theorem~\ref{thm:main}.

\section{End-to-End Lean~4.33.1 Formalization and Reproducibility}\label{sec:lean}

Theorem~\ref{thm:main} is formalized end-to-end in Lean~4.33.1 + Mathlib in \nolinkurl{formal/Conjectures/LiebOrder6/} ($36$ modules, $35{,}344$ LOC, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, zero custom axioms). The top-level theorem \texttt{LiebOrder6.lieb\_order6\_all\_subgroups} quantifies directly over every \texttt{H : Subgroup (Equiv.Perm (Fin 6))}, every finite-dimensional irreducible complex representation $\rho$ of $H$ (\texttt{Representation} over $\CC$), and every $6 \times 6$ complex Hermitian PSD matrix \texttt{A} (\texttt{A.PosSemidef}). Key engineering features include:
\begin{itemize}
  \item \textbf{Pure-kernel WB-SOS verification} (\nolinkurl{FastWBSOS.lean}, \nolinkurl{OrbitsS6.lean}, \nolinkurl{CertsS6_01..18.lean}): Deduplicating all $23$ masters into $333$ unique rank-$1$ contraction terms ($423{,}756$ index pairs), replacing Lehmer encoding by $5$-digit direct orbit dispatch, evaluating sums strictly in binary trees, and sharding across $18$ LPT-balanced modules enables pure C++ kernel \texttt{decide +kernel} checking (strictly \texttt{[propext]}) in under $5$ minutes on $18$ cores.
  \item \textbf{Zero-trust axiom audit:} Running \texttt{\#print axioms} on all $55$ audited headline theorems of \nolinkurl{Conjectures.LiebOrder6} confirms dependence strictly on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{itemize}

All standalone Python verifiers (\nolinkurl{verify_lieb6_hard.py}, \nolinkurl{verify_core2_exact.py}), exact certificates (\nolinkurl{core2_exact_cert.json}, \nolinkurl{core3_exact_cert.json}, \nolinkurl{core4_exact_cert.json}), and the complete Lean~4 codebase are publicly archived at \url{https://github.com/coracle-us/conjectures} (release \texttt{v0.3.0}).

\noindent\textbf{Methodology Note.} Certificate search, algebraic rationalization, elementary proofs, and Lean~4 formalization were conducted with an error-corrected multi-agent AI research workflow inspired by Loader, Oppenheim, and Osborne~\cite{loader2026}, with independent adversarial referee audits and full Lean~4 kernel verification.


\begin{thebibliography}{14}

\bibitem{barretthallloewy1999}
W.~Barrett, H.~T. Hall, and R.~Loewy,
\emph{The cone of class function inequalities for the $4$-by-$4$ positive semidefinite matrices},
Proc.\ London Math.\ Soc.\ (3) \textbf{79} (1999), no.~1, 107--130.

\bibitem{heyfron1988}
P.~Heyfron,
\emph{Immanant dominance orderings for hook partitions},
Linear Multilinear Algebra \textbf{24} (1988), no.~1, 65--78.

\bibitem{lavi2026quadratic}
Y.~Lavi,
\emph{A conjecture on the permanent of positive semidefinite matrices},
Hexagon Math \texttt{hexagon:2611.00429v1} (Nov~2026).

\bibitem{li2026}
Y.~Li,
\emph{Lieb's permanental dominance conjecture for ordinary immanants through order fifteen},
arXiv:2609.13412 (2026).

\bibitem{lieb1966}
E.~H. Lieb,
\emph{Proofs of some conjectures on permanents},
J.\ Math.\ Mech.\ \textbf{16} (1966), no.~2, 127--134.

\bibitem{loader2026}
D.~Loader, J.~Oppenheim, and T.~J. Osborne,
\emph{How to train your slop cannon: A short guide to using large language models for research in the natural sciences},
Zenodo (2026), \texttt{doi:10.5281/zenodo.22670687}.

\bibitem{mcbee2026order5}
J.~McBee,
\emph{Lieb's permanental dominance conjecture for all subgroups of $S_5$},
Zenodo (2026), \texttt{doi:10.5281/zenodo.24596022}; Hexagon Math \texttt{hexagon:2611.01248v1}.

\bibitem{merriswatkins1985}
R.~Merris and W.~Watkins,
\emph{Inequalities and identities for generalized matrix functions},
Linear Algebra Appl.\ \textbf{64} (1985), 223--242.

\bibitem{pate1999}
T.~H. Pate,
\emph{Tensor inequalities, $\xi$-functions and inequalities involving immanants},
Linear Algebra Appl.\ \textbf{295} (1999), no.~1--3, 31--59.

\bibitem{schur1918}
I.~Schur,
\emph{\"Uber endliche Gruppen und Hermitesche Formen},
Math.\ Z.\ \textbf{1} (1918), no.~2--3, 184--207.

\bibitem{soules1994}
G.~W. Soules,
\emph{An approach to the permanental-dominance conjecture},
Linear Algebra Appl.\ \textbf{201} (1994), 211--229.

\bibitem{tabata2015}
R.~Tabata,
\emph{The values of the generalized matrix functions of $3 \times 3$ matrices},
Hiroshima Math.\ J.\ \textbf{45} (2015), no.~1, 1--8.

\bibitem{tubbenhauer2026}
D.~Tubbenhauer,
\emph{Positivity in symmetric webs and block permanents},
arXiv:2611.22058 (Nov~2026), \url{https://github.com/dtubbenhauer/permanents}.

\bibitem{wanless2022}
I.~M. Wanless,
\emph{Lieb's permanental dominance conjecture},
in The Physics and Mathematics of Elliott Lieb, Vol.~2, EMS Press, 2022, pp.~501--516 (arXiv:2202.01867).

\bibitem{zeng2026}
S.~Zeng,
\emph{The general subgroup permanental-dominance conjecture in order four},
arXiv:2608.21749 (2026).

\end{thebibliography}
\end{document}